\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.05in,headheight=14pt,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Uniform Turán densities of single hypergraphs are not well-ordered},pdfauthor={Tom Light}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\pu}{\pi_{\mathrm u}}
\newcommand{\spec}{\Pi_{\mathrm u}}
\newcommand{\sym}{^{(\mathrm s)}}

\newcommand{\E}{\mathbb E}

\newcommand{\rev}{\operatorname{rev}}
\title{\bfseries Uniform Tur\'an densities of single\\hypergraphs are not well-ordered}
\author{Tom Light}
\date{}
\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
We answer Problem 3.13 of Schacht's ICM 2022 survey in the negative. We construct a strictly decreasing infinite sequence of vertex-set uniform Tur\'an densities, each realized by a single forbidden $3$-uniform hypergraph. We first show that if the feasible triples of a finite palette are closed under coordinatewise maximum and contain no constant triple, then its Lagrangian is the uniform Tur\'an density of a single hypergraph. We apply this criterion to palettes built from a path with two leaves at one end. Eliminating the path variables gives a continued fraction whose strict decrease persists after optimization.
\end{abstract}

\section{The single forbidden hypergraph problem}
Let $F$ be a finite $3$-uniform hypergraph, or $3$-graph, with at least one edge. Following Schacht \cite[Definition 3.1]{Schacht}, let $\pu(F)$ be the supremum of all $p\in[0,1]$ such that for every $\eta>0$ there exist arbitrarily large $F$-free $3$-graphs $H$ satisfying
\begin{equation}\label{box}
 e_H(X,Y,Z)\ge p|X||Y||Z|-\eta |V(H)|^3
 \qquad (X,Y,Z\subseteq V(H)).
\end{equation}
Here $e_H(X,Y,Z)$ counts ordered triples in $X\times Y\times Z$ whose underlying set is an edge. The three sets may overlap. Copies of $F$ need not be induced.

Schacht \cite[Problem 3.13, p.~4652]{Schacht} asked whether $\spec=\{\pu(F): F\text{ is a }3\text{-graph}\}$ is well-ordered in the usual order on the reals.
\begin{theorem}\label{main}
There are finite $3$-graphs $F_1,F_2,\ldots$ with
\[
  \pu(F_1)>\pu(F_2)>\pu(F_3)>\cdots .
\]
In particular, $\spec$ is not well-ordered.
\end{theorem}

King, Sales and Sch\"ulke \cite{KSS} proved the failure of well-ordering for forbidden families and observed that finite families suffice. King, Piga, Sales and Sch\"ulke \cite{KPSS} showed that every finite palette Lagrangian is realized by a finite forbidden family. The distinction matters because forbidding several graphs together can give a strictly smaller uniform density than forbidding any one of them \cite{LSWZ}.

Our proof has two steps. A closure property of a palette allows us to replace the family by one forbidden graph without changing the value. We then construct palettes with this property for which extending a path by one vertex strictly lowers the optimum.
\newpage
\section{Palettes and vertex sets}\label{pal}
A palette $P=(C,T)$ consists of a finite nonempty set of colors and a set $T\subseteq C^3$ of feasible ordered triples. We say that $P$ colors $F$ if some linear order on $V(F)$ and some coloring $\chi$ of its unordered pairs satisfy
\[
  \bigl(\chi(ij),\chi(ik),\chi(jk)\bigr)\in T
  \quad\text{for every edge }\{i,j,k\}\text{ with }i<j<k.
\]
For a probability vector $x$ on $C$ write
\[
 d(P,x)=\sum_{(i,j,k)\in T}x_i x_j x_k,\qquad
 \lambda(P)=\max_x d(P,x),\qquad d(P)=|T|/|C|^3 .
\]
A homomorphism $P\to Q$ is a map of colors taking feasible triples to feasible triples. If $P$ colors $F$ and $P\to Q$, then $Q$ colors $F$.

\begin{lemma}\label{lam}
For the density in \eqref{box},
\[
 \pu(F)=\sup_{P\text{ does not color }F}d(P)
       =\sup_{P\text{ does not color }F}\lambda(P).
\]
\end{lemma}
\begin{proof}
Taking $X=Y=Z=U$ in \eqref{box} gives at least $p\binom{|U|}{3}-\eta |V(H)|^3/6$ edges in $U$. Thus $\pu(F)$ is at most the density defined using a single vertex set. Lamaison's theorem \cite[Theorem 1.1]{Lam} identifies the latter with the first supremum, which is at most the second.

For the reverse inequality, fix $P$ that does not color $F$ and a probability vector $x$. Independently assign a color with law $x$ to each pair of $[N]$. In the natural order, take as edges exactly the triples satisfying the palette rule. This gives an $F$-free $3$-graph, since any copy would inherit an order and a coloring. Put $p=d(P,x)$. For fixed $X,Y,Z$,
\[
 \E e_H(X,Y,Z)\ge p|X||Y||Z|-3N^2
\]
because at most $3N^2$ triples repeat a vertex. Changing one pair color affects at most $6N$ ordered triples. The bounded differences inequality \cite{McD} gives
\[
 \Pr\bigl(e_H(X,Y,Z)<\E e_H(X,Y,Z)-\eta N^3/2\bigr)
 \le \exp\bigl(-\eta^2 N^2/36\bigr).
\]
Indeed the sum of squared difference bounds is at most $18N^4$. For fixed $\eta>0$ and large $N$, $3N^2\le\eta N^3/2$ and the union bound over at most $8^N$ choices is less than one. Thus $\pu(F)\ge p$. Maximizing over $x$ proves the result.
\end{proof}
\newpage
\section{Realization by one forbidden graph}
Call $P$ \emph{max-closed} if there is a linear order on its colors in which the coordinatewise maximum of any two feasible triples is feasible. The reversal $\rev P$ reverses each triple and is max-closed in the same order.

\begin{lemma}\label{real}
If $P$ is max-closed and has no triple $(c,c,c)$, then $\lambda(P)\in\spec$.
\end{lemma}
\begin{proof}
If the relation is empty, take $F$ to be a single edge. Otherwise restrict $P$ to a smallest set of colors retaining $\lambda(P)$. The induced palette is still max-closed. Every maximizing vector now has full support, as a zero coordinate would allow another deletion. Removing even one feasible triple strictly lowers the maximum. Indeed, a vector retaining the old value would also maximize the old polynomial, so the deleted term would have positive weight. Thus $P$ is reduced in the sense of \cite{KPSS}.

By King, Piga, Sales and Sch\"ulke \cite[Theorem 2.6]{KPSS}, there is a finite family $\mathcal H$ such that $P$ colors no member and every palette $R$ with $d(R)>\lambda(P)$ colors some member. Indeed, among palettes of a given size coloring no member, a blow-up of $P$ maximizes the number of feasible triples. Its density is $d(P,x)$ with $x$ the relative sizes of the color classes. Also $\lambda(P)<1$ because every probability vector gives positive mass to some constant triple. Thus $\mathcal H$ is nonempty.

For every $H\in\mathcal H$ and every vertex order form a palette whose colors are the pairs lying in edges and whose triples are $(ij,ik,jk)$ for edges $i<j<k$. List these palettes as $Q_1,\ldots,Q_h$. None maps to $P$ or $\rev P$, since such a map, reversing the order if needed, would color $H$. Pairs outside all edges may be colored arbitrarily.

By Kr\'al', Ku\v{c}er\'ak, Lamaison and Tardos \cite[Theorem 16]{KKLT}, a single $F$ colored by every $Q_i$ and not by $P$ exists if, for each $j$, the palette
\[
 Q_j\times S_j,\qquad S_j=\prod_{i\ne j} Q_i\sym ,
\]
maps to neither $P$ nor $\rev P$. Products use the relation coordinate by coordinate. In the symmetrization $Q_i\sym$ one reorders the vertices of each colored triangle in all six ways, replacing the color of a reversed pair by its clone \cite[Section 2]{KKLT}. Every pair can occupy any slot in either orientation. Hence every color of $S_j$ occurs in every slot, as each color of $Q_i$ occurs in a triangle. An empty product has one color and its constant triple.

Suppose $\phi:Q_j\times S_j\to P$ is a homomorphism. Set $g(c)=\max_s\phi(c,s)$. For a feasible triple $(c_1,c_2,c_3)$ of $Q_j$ and each $k=1,2,3$, choose a triple of $S_j$ whose $k$th entry attains the maximum defining $g(c_k)$. This is possible by the slot observation above. Pairing each such triple with $(c_1,c_2,c_3)$ gives three feasible triples of the product. The coordinatewise maximum of their images is the triple of $g$-values and is feasible. This gives $g:Q_j\to P$, a contradiction. The same proof applies to $\rev P$.

The resulting $F$ has an edge, since $P$ does not color it. Every palette $R$ with $d(R)>\lambda(P)$ receives a map from some $Q_i$ by the coloring of a member of $\mathcal H$, so it colors $F$. Since $P$ does not color $F$, Lemma~\ref{lam} gives $\pu(F)=\lambda(P)$.
\end{proof}
\newpage
\section{A path with two terminal leaves}\label{path}
For $n\ge1$ let $X$ be the tree consisting of the path $1,\ldots,n$ and two more vertices $L,R$, both attached to $n$. Direct the edges away from $1$. Order the colors of $P_n$ by
\[
  \alpha<\beta<1<\cdots<n<L<R<d_1<d_2<B.
\]
Set $A=\{\alpha,\beta\}$ and $Y=X\cup\{d_1,d_2\}$, identifying $X$ with its vertex set. The following table lists all feasible triples.
\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}cll@{}}
\hline
 & Triples & Conditions\\ \hline
1 & $(u,B,B)$ & $u\in A\cup Y$\\
2 & $(c,y,B),\ (c,B,y)$ & $c\in A,\ y\in Y$\\
3 & $(y,z,B)$ & $y,z\in Y,\ y<z$\\
4 & $(d_1,B,d_2)$ & \\
5 & $(c,i,j)$ & $c\in A,\ i\to j$ in $X$\\
6 & $(\alpha,\beta,1)$ & \\ \hline
\end{tabular}
\end{center}
There is no constant triple. To check max-closure, row 1 absorbs every row and row 4 gives row 4 or row 1 against any row. Row 6 is below every other triple. Two triples in row 2 give row 2 or row 1. With row 3 they give row 3 or row 1, and with row 5 they give row 2. The maximum of two strictly increasing pairs is strictly increasing, which handles row 3 against rows 3 and 5. Finally, for two edges in row 5, the one with larger source has larger target. For equal sources one simply takes the larger target. This proves the claim, including $n=1$.

Let $a,b,s$ be the total weights on $A,\{B\},Y$, respectively, and let $w$ be the vector of weights on $X$. For a vector $u$ on $X$ write
\[
 D(u)=\sum_i u_i^2,\qquad E(u)=\sum_{i\to j} u_i u_j .
\]
Fix $a,b,s,w$. Rows 3 and 4 contribute $b(s^2-D(w)-(p_1-p_2)^2)/2$, where $p_i$ is the weight of $d_i$. Only row 6 depends on the split within $A$, through the product of the two weights. Equal splits of $a$ and of $s-\|w\|_1$ are therefore optimal. Summing the rows gives
\begin{equation}\label{obj}
 b^2(1-b)+2bas+\tfrac12bs^2+\Phi(w),\qquad
 \Phi(w)=aE(w)-\tfrac b2D(w)+\tfrac{a^2}4 w_1 .
\end{equation}
We maximize over $a,b,s\ge0$ with $a+b+s=1$ and $w\ge0$ with $\|w\|_1\le s$. The two extra colors $d_1,d_2$ allow unused mass in this last constraint. We next show that the unconstrained maximum of $\Phi$ is feasible at all parameters needed for the comparison.
\newpage
\section{Strict decrease}
\begin{proof}[Proof of Theorem~\ref{main}]
Write $U=1-b$ and, for $U>0$, put $z=a/U$, $v=w/U$. Then $\|v\|_1\le1-z$. The objective \eqref{obj} becomes $b^2U+bU^2 A_0+U^3 C_0$, where
\[
 A_0=2z(1-z)+\tfrac12\bigl((1-z)^2-D(v)\bigr),\qquad
 C_0=zE(v)+z^2v_1/4 .
\]
The tree is bipartite, so $E(v)$ is at most the product of the masses of its two classes and hence at most $(1-z)^2/4$. In particular,
\[
 0\le C_0\le z(1-z)/4\le 1/16,\qquad
 8C_0\le A_0\le \tfrac23-\tfrac32(z-1/3)^2 .
\]
The lower bound on $A_0$ uses $D(v)\le(1-z)^2$. Since $a=b=1/2$ gives $1/8$, no maximizer has $b=0$ or $b=1$.

\paragraph{Locating the maximum.}
Fix $z,v$ at a maximizer. We can vary $t=U/b>0$ freely, obtaining
\[
 p(t)=\frac{t+A_0t^2+C_0t^3}{(1+t)^3},\qquad
 (1+t)^4p'(t)=1+(2A_0-2)t+(3C_0-A_0)t^2 .
\]
The last polynomial is strictly decreasing on $[0,\infty)$, and at $1$ it is at most $-1+2/3+3/16<0$. Thus $t<1$. If $z=0$, optimality requires $v=0$, and the derivative in $z$ there is $bU^2>0$. Hence $z>0$. Decreasing $z$ with $t,v$ fixed is feasible, so the derivative in $z$ is nonnegative. This gives
\[
 3z\le 1+t\bigl(E(v)+zv_1/2\bigr)
 \le 1+\tfrac{t}{4}(1-z^2)<5/4 .
\]
Consequently, at every maximizer,
\begin{equation}\label{range}
 0<r:=a/b=tz<5/12,\qquad s/b=t(1-z)>r .
\end{equation}

\paragraph{Eliminating the tree.}
Keep any $a,b,s$ satisfying \eqref{range}. Let $K$ be the adjacency matrix of $X$. For every real vector $u$,
\[
 D(u)-E(u)=\tfrac12u_1^2+\tfrac12\sum_{i=1}^{n-1}(u_i-u_{i+1})^2
       +\sum_{j\in\{L,R\}}(u_j-u_n/2)^2 .
\]
Thus $I-rK$ is positive definite since $u^\top(I-rK)u\ge(1-2r)D(u)$. Let $e_1$ be the first coordinate vector. Since
\[
 \Phi(w)=-\tfrac b2 w^\top(I-rK)w+\tfrac{a^2}{4}e_1^\top w,
\]
the unconstrained maximizer and its value are
\[
 w_*=\frac{a^2}{4b}x,\qquad
 x=(I-rK)^{-1}e_1,\qquad \Phi(w_*)=\frac{a^4}{32b}x_1 .
\]
\newpage
The two leaf equations give $x_L=x_R=rx_n$. Eliminating the leaves changes the last path diagonal from $1$ to $1-2r^2$. Each subsequent elimination subtracts $r^2$ times the reciprocal of the current pivot from the preceding diagonal. Thus, with
\[
 f_r(u)=\frac{1}{1-r^2u},\qquad q_n=f_r(2),\qquad q_i=f_r(q_{i+1})\quad(i<n),
\]
the reciprocal pivots are $q_i$ and back substitution gives
\[
 x_1=q_1=f_r^{\circ n}(2),\qquad x_i=rq_i x_{i-1}\quad(2\le i\le n).
\]
For $0<r<5/12$ the function is strictly increasing on $[0,2]$ and $f_r(2)<72/47<8/5$. Thus $0<q_i<8/5$, each path weight after the first is less than $2/3$ of the preceding one, and the two leaves together weigh less than $x_n$. It follows that
\[
 \|x\|_1<\tfrac85\left(\sum_{j\ge0}(2/3)^j+1\right)<8,\qquad
 \frac{\|w_*\|_1}{b}<2r^2<r<\frac sb .
\]
This proves feasibility for every path length at these same parameters.

\paragraph{Comparing consecutive lengths.}
Choose $a,b,s$ from a maximizer for $P_{n+1}$. By \eqref{range}, at both lengths the maximum in $w$ is the unconstrained one. The terms outside $\Phi$ in \eqref{obj} agree. As $f_r(2)<2$ and $f_r$ is strictly increasing, we have
\[
 \lambda(P_n)-\lambda(P_{n+1})
 \ \ge\ \frac{a^4}{32b}\bigl(f_r^{\circ n}(2)-f_r^{\circ(n+1)}(2)\bigr)>0 .
\]
Applying Lemma~\ref{real} to each $P_n$ gives the required $F_n$.
\end{proof}

\paragraph{Related results.}
Li and Liu \cite[Theorem 1.1]{LL} transfer a finite forbidden family to a single graph with a transformed density, using a parameter whose threshold depends on the family. Lemma~\ref{real} preserves the value for max-closed palettes. For single $3$-graphs, Yang \cite{Yang} obtains the increasing sequence $2(k-1)/(27k)$, $k\ge2$. Lin, Ma and Zhou \cite[Corollary 1.11]{LMZ} prove failure of well-ordering for the vertex--pair and cherry densities, including Schacht's Problem 4.3(iii). Theorem~\ref{main} concerns vertex sets as in \eqref{box}.

\paragraph{Verification and use of AI.}
ChatGPT was used to develop the proof, draft the paper and write and run \texttt{Check\_Palettes.py}. The script checks finite instances and exact identities. The proof above does not depend on the script. Parts of the work have been checked and understood by a human.

\end{document}